\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs}
\usepackage[margin=26mm]{geometry}
\usepackage{tikz}
\usepackage{microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{1D3541}
\definecolor{linkink}{HTML}{125968}
\definecolor{fixed}{HTML}{C4E3DE}
\definecolor{regular}{HTML}{C2D1E7}
\definecolor{closing}{HTML}{F6E6CB}
\definecolor{nine}{HTML}{F9C879}
\definecolor{field}{HTML}{F3F6F7}
\definecolor{stripshade}{HTML}{81929A}
\hypersetup{colorlinks=true,urlcolor=linkink,linkcolor=linkink,
  pdftitle={A corner of side nine in simple perfect squared rectangles},
  pdfauthor={Joshua Wicoff},
  pdfsubject={Open Inquiry, preprint v1.1, 26 December 2026},
  pdfkeywords={squared rectangles, perfect tilings, corner of side nine, dissection}}
\newdimen\TileUnit
\newcommand{\Tile}[5]{%
  \edef\TileX{\the\dimexpr\TileUnit*#1\relax}%
  \edef\TileY{\the\dimexpr\TileUnit*#2\relax}%
  \edef\TileS{\the\dimexpr\TileUnit*#3\relax}%
  \path[draw=ink,fill=#4] (\TileX,\TileY) rectangle ++(\TileS,\TileS);
  \ifnum#5=1\relax
    \edef\LabelX{\the\dimexpr\TileX+\TileS/2\relax}%
    \edef\LabelY{\the\dimexpr\TileY+\TileS/2\relax}%
    \node[inner sep=0pt,text=ink,font=\sffamily\scriptsize] at (\LabelX,\LabelY) {#3};
  \fi
}
\newcommand{\InsetStrip}{%
  \edef\ClipX{\the\dimexpr\TileUnit*18\relax}%
  \edef\ClipY{\the\dimexpr\TileUnit*14\relax}%
  \edef\ClipH{\the\dimexpr\TileUnit*3\relax}%
  \path[draw=ink,fill=stripshade] (\ClipX,\ClipY) rectangle ++(\the\TileUnit,\ClipH);
}
\title{\bfseries A corner of side nine in\\simple perfect squared rectangles\\[5pt]
  \large\normalfont The next order, its unique dissection and an infinite family}
\author{Joshua Wicoff\\[2pt]\small Independent Researcher\\
  \small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}
\date{\small \href{https://joshuawicoff.com/corner-nine/}{Open Inquiry} \textperiodcentered{} Preprint v1.1 \textperiodcentered{} 26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Excluding Zbigniew Moroń’s classical $33 \times 32$ dissection, the least order of a simple perfect integer squared rectangle with a corner square of side 9 is \textbf{44}. The minimizer is unique up to isometry and measures $629 \times 407$. We give an explicit certificate. A computer-assisted proof reduces the classification to the completion of a 24-tile patch, with neither exterior dimension bounded in advance. We also construct a primitive example at every order $91 + 70k$ for integers $k \ge 0$. Two recurrences preserve a finite set of comparisons. Three corner tiles suffice to locate any new rectangular union, even one that reaches all the way back to the initial tiles.
\end{abstract}

\section{Questions and conventions}

A squared rectangle is a finite dissection of a Euclidean rectangle into at least two closed squares with disjoint interiors. Its \textbf{order} is the number of tiles. We require positive integer side lengths. A dissection is \textbf{perfect} if the lengths are pairwise distinct, \textbf{primitive} if their greatest common divisor is one, and \textbf{simple} if no proper rectangle is a union of two or more whole tiles. A square counts as a rectangle both for the exterior and for this last test. Four tiles may meet at a point. A corner of side 9 means that a tile at an exterior vertex has side 9. Isometries include reflections. A triple $(x,y,s)$ specifies the lower-left corner and the side of a tile.

Zbigniew Moroń [1] gave the order-nine example. His argument for infinitely many perfect rectangles does not require simplicity. For instance, adjoining a square along the longer side of a completed rectangle leaves the old rectangle as a proper tiled subset. Stuart Anderson [4] credits Ian Gambini [2] with the sharp integer bounds of 9 at a corner and 5 on the boundary, and with two compound extensions of Moroń’s dissection. Neither bound enters our proofs.

Brian Trial [3,4] developed Ell-grow, which extends an unfinished L-shaped region, and found examples with corner sizes 10 through 14. Anderson [3--5] identified a 20-square L in a finite-window analysis subject to his computational reductions. Using Ell-grow, he produced a \textbf{simple} order-50 rectangle of dimensions $4270 \times 3885$ with a corner of side 9. This disproved the conjecture that Moroń’s was the only such simple rectangle.

Anderson’s first two further questions [4] ask for the minimum order after excluding Moroń and for infinitely many primitive examples. As of 26 December 2026, the account in [6] gave the interval 27--50 for the first question and asked the second. We impose no primitivity condition on the minimum. Uniqueness at that minimum is an additional assertion.

\textbf{Theorem 1 (finite classification).} Among simple perfect integer squared rectangles with a corner of side 9 and order at most 44 there are exactly two isometry classes. Their orders are 9 and 44. The first is Moroń’s. The least order beyond it is therefore 44, and the minimizer is unique up to isometry.

\textbf{Theorem 2 (construction).} For each integer $k \ge 0$ there is a primitive simple perfect integer squared rectangle of order $91 + 70k$ with a southwest square of side 9. Its width divided by its height decreases strictly with $k$ and stays above one.

Section 2 certifies existence independently of the search. Sections 3--5 give the finite enumeration. Sections 6--8 and Tables A--C prove Theorem 2 by induction from explicit integer checks. Section 9 explains the signs and the five-step sampling. The accompanying \href{https://joshuawicoff.com/corner-nine/corner-nine-supplement.zip}{reproducibility supplement v1.1} gives the complete program and commands.

\section{The two certificates}

A normalized representative of Moroń’s $33 \times 32$ exception has the following triples.

{\small
\begin{verbatim}
(0,0,9)   (0,9,8)   (8,9,1)   (9,0,10)   (8,10,7)
(15,10,4) (0,17,15) (19,0,14) (15,14,18)
\end{verbatim}
}

The next Bouwkamp code gives the dissection of order 44. The header specifies order, width and height. Begin each group at the leftmost free position in the highest incomplete row. Place the listed squares from left to right with a common top, filling that contiguous free run. At depth $d$ below the top, a square of side $s$ has bottom ordinate $407-d-s$.

{\small
\begin{verbatim}
44 629 407
(176,234,219)(118,58)(31,188)(92,48,73,63,16)
(47)(23,25)(54,64)(110)(21,2)(100)(32,81)
(24,30)(20,27,49)(18,6)(15,29,12)(5,22)
(8,7,3)(17)(4,14)(1,10)(9)
\end{verbatim}
}

The 44 sides are distinct, the smallest is 1, and their squared lengths sum to $256003 = 629 \cdot 407$. A unit-cell check assigns every cell exactly one owner. Clockwise from the southwest, the corner sizes are 9, 176, 219 and 188.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{363pt}
\centering\sffamily\footnotesize A. Order 44 \quad $629 \times 407$\par\smallskip
\begin{tikzpicture}[line width=.35pt,line join=round]
  \TileUnit=37508sp\relax
  \Tile{0}{231}{176}{field}{1}
  \Tile{176}{173}{234}{field}{1}
  \Tile{410}{188}{219}{field}{1}
  \Tile{0}{113}{118}{field}{1}
  \Tile{118}{173}{58}{field}{1}
  \Tile{410}{157}{31}{field}{1}
  \Tile{441}{0}{188}{field}{1}
  \Tile{118}{81}{92}{field}{1}
  \Tile{210}{125}{48}{field}{1}
  \Tile{258}{100}{73}{field}{1}
  \Tile{331}{110}{63}{field}{1}
  \Tile{394}{157}{16}{field}{0}
  \Tile{394}{110}{47}{field}{1}
  \Tile{210}{102}{23}{field}{0}
  \Tile{233}{100}{25}{field}{0}
  \Tile{0}{59}{54}{fixed}{1}
  \Tile{54}{49}{64}{fixed}{1}
  \Tile{331}{0}{110}{field}{1}
  \Tile{210}{81}{21}{field}{0}
  \Tile{231}{100}{2}{field}{0}
  \Tile{231}{0}{100}{field}{1}
  \Tile{118}{49}{32}{fixed}{1}
  \Tile{150}{0}{81}{field}{1}
  \Tile{0}{35}{24}{fixed}{0}
  \Tile{24}{29}{30}{fixed}{1}
  \Tile{54}{29}{20}{fixed}{0}
  \Tile{74}{22}{27}{fixed}{1}
  \Tile{101}{0}{49}{fixed}{1}
  \Tile{0}{17}{18}{fixed}{0}
  \Tile{18}{29}{6}{fixed}{0}
  \Tile{18}{14}{15}{fixed}{0}
  \Tile{33}{0}{29}{fixed}{1}
  \Tile{62}{17}{12}{fixed}{0}
  \Tile{74}{17}{5}{fixed}{0}
  \Tile{79}{0}{22}{fixed}{0}
  \Tile{0}{9}{8}{fixed}{0}
  \Tile{8}{10}{7}{fixed}{0}
  \Tile{15}{14}{3}{fixed}{0}
  \Tile{62}{0}{17}{fixed}{0}
  \Tile{15}{10}{4}{fixed}{0}
  \Tile{19}{0}{14}{fixed}{0}
  \Tile{8}{9}{1}{fixed}{0}
  \Tile{9}{0}{10}{fixed}{0}
  \Tile{0}{0}{9}{nine}{0}
\end{tikzpicture}
\end{minipage}\par\medskip
\begin{minipage}[t]{191pt}
\centering\sffamily\footnotesize B. Restart patch \quad $150 \times 113$\par\smallskip
\begin{tikzpicture}[line width=.35pt,line join=round]
  \TileUnit=82138sp\relax
  \Tile{0}{59}{54}{fixed}{1}
  \Tile{54}{49}{64}{fixed}{1}
  \Tile{118}{49}{32}{fixed}{1}
  \Tile{0}{35}{24}{fixed}{1}
  \Tile{24}{29}{30}{fixed}{1}
  \Tile{54}{29}{20}{fixed}{1}
  \Tile{74}{22}{27}{fixed}{1}
  \Tile{101}{0}{49}{fixed}{1}
  \Tile{0}{17}{18}{fixed}{1}
  \Tile{18}{29}{6}{fixed}{0}
  \Tile{18}{14}{15}{fixed}{1}
  \Tile{33}{0}{29}{fixed}{1}
  \Tile{62}{17}{12}{fixed}{1}
  \Tile{74}{17}{5}{fixed}{0}
  \Tile{79}{0}{22}{fixed}{1}
  \Tile{0}{9}{8}{fixed}{0}
  \Tile{8}{10}{7}{fixed}{0}
  \Tile{15}{14}{3}{fixed}{0}
  \Tile{62}{0}{17}{fixed}{1}
  \Tile{15}{10}{4}{fixed}{0}
  \Tile{19}{0}{14}{fixed}{1}
  \Tile{8}{9}{1}{fixed}{0}
  \Tile{9}{0}{10}{fixed}{0}
  \Tile{0}{0}{9}{nine}{1}
\end{tikzpicture}
\end{minipage}\hspace{12pt}%
\begin{minipage}[t]{161pt}
\centering\sffamily\footnotesize C. Corner detail \quad $19 \times 17$\par\smallskip
\begin{tikzpicture}[line width=.35pt,line join=round]
  \TileUnit=544983sp\relax
  \Tile{0}{9}{8}{fixed}{1}
  \Tile{8}{10}{7}{fixed}{1}
  \Tile{15}{14}{3}{fixed}{1}
  \Tile{15}{10}{4}{fixed}{1}
  \Tile{8}{9}{1}{fixed}{1}
  \Tile{9}{0}{10}{fixed}{1}
  \Tile{0}{0}{9}{nine}{1}
  \InsetStrip
\end{tikzpicture}
\end{minipage}
\par\smallskip
{\footnotesize\sffamily \textcolor{fixed}{\rule{8pt}{8pt}}~24-tile patch \quad \textcolor{nine}{\rule{8pt}{8pt}}~Side 9 \quad \textcolor{stripshade}{\rule{8pt}{8pt}}~Part of side 15\par}
\caption{The $629 \times 407$ dissection, its 24-tile patch and a $19 \times 17$ southwest detail, at separate scales. The seven complete squares in the detail have total area 320. The shaded $1 \times 3$ strip $[18,19] \times [14,17]$ is part of the tile $(18,14,15)$. Numbers inside tiles give selected side lengths.}
\end{figure}

\textbf{Whole-tile area.} The boundary of a rectangular union lies along tile edges, so its sides lie on horizontal and vertical tile-edge lines. The 25 distinct abscissae and 21 ordinates yield $300 \cdot 210 = 63000$ candidate boxes. In each box sum the areas of all tiles wholly contained in it. Disjoint interiors and closedness make equality with the area of the box necessary and sufficient. Equality occurs just for the 44 single tiles and the exterior.

\textbf{Boundary check.} Independently, let $(x,y,s)$ and $(u,v,t)$ be prospective southwest and northeast tiles. They may coincide. Require $x \le u$, $y \le v$, $x+s \le u+t$ and $y+s \le v+t$, so both fit inside $[x,u+t] \times [y,v+t]$. Inspect every unit segment of the perimeter away from the exterior walls. Reject the box if the cells on the two sides of any such segment have the same owner. This detects exactly a cut through a tile, since the coordinates are integers. Without a cut the box is a union of whole tiles.

Of 645 eligible ordered pairs, 45 survive, accounting for the individual tiles and the exterior. The same check gives 10 out of 27 for Moroń. Thus both certificates give simple perfect tilings, each with a unit tile.

\section{A complete search with both outer dimensions free}

\subsection{Orientation and the first choice}

Tile axes are forced. Join interior points by a polygonal path in the rectangle, avoiding vertices and crossing seams transversely. Across a positive-length contact the two squares have the same pair of edge directions. An outer side fixes these directions everywhere. Through the relative interior of any vertical edge take a horizontal line avoiding all vertices. The abscissa is a sum of integer widths from the left wall. Interchanging axes proves integrality of ordinates. This includes four-way junctions.

Move the unique 9 to the southwest. It cannot span an exterior side. Otherwise the rest is a proper rectangle of several tiles or a single second square of side 9. Thus the 9 has a neighbour on each wall. They cannot both exceed 9, since they would overlap just northeast of $(9,9)$. The two sides are distinct, so the smaller side $c$ lies in $\{1,\ldots,8\}$. Orient the dissection with that neighbour above the 9. The right neighbour need only exceed $c$. The search also allows both neighbours to be smaller than 9. The unique 9 and strict ordering of the neighbours fix the representative even for a square exterior.

\subsection{The staircase lemma}

The occupied region is a closed lower set in the first quadrant. With each point it contains the rectangle from the origin to that point. Its exposed staircase has starts $(x_i,y_i)$, $0 \le i < m$, ordered by increasing $x$ and decreasing $y$, both strict. It begins at the current height on the vertical axis and ends at the current width on the horizontal axis. Between consecutive starts the boundary goes right and then down. Use the clearances

\[
W_i=x_{i+1}-x_i,\qquad H_i=y_{i-1}-y_i,\qquad d_i=\min(W_i,H_i),
\]

with a missing distance taken as infinity. At junction $i$ the two facing legs have lengths $W_i$ and $H_{i+1}$. An interior start pins the lower-left corner of a remaining square. Indeed, by finiteness some tile covers points approaching the start from the northeast and contains the start. The occupied legs prevent entry from the left or below. At an axial start the wall replaces one constraint. The tile can be absent if that extent is final. Absence behaves like infinity in a comparison with a finite side.

\textbf{Lemma 3.1.} Suppose $m \ge 3$. For any pair $i,i+1$ with $W_i \le H_i$ and $H_{i+1} \le W_{i+1}$, every completion has a tile at $i$ of side at most $W_i$ or a tile at $i+1$ of side at most $H_{i+1}$, possibly both. Such an eligible pair always exists.

\textbf{Proof.} If both tiles exceeded their facing legs they would overlap near the common tip $(x_{i+1},y_i)$. If the left endpoint is absent, the top wall at $y_i$ forces the right tile to fit. The other end is symmetric. At least one of the two starts is interior. Mark each start $W$ when $W_i \le H_i$ and $H$ otherwise. The first is $W$ and the last $H$. The first $H$ has a $W$ predecessor.\hfill\(\square\)

\textbf{Disjoint branching.} The two choices are alternative children of the same node. At the right start try all permitted unused positive integer sizes through $H_{i+1}$. In the other branch try the left start through $W_i$. Only in that branch raise the surviving right start’s inclusive minimum to the larger of its old value and $H_{i+1}+1$, using the gap before placement. A tile there must then be too large for the old right choice. An axial absence remains allowed. Thus a completion fitting on both sides is assigned to the right branch alone.

\textbf{Update.} Remove the chosen start $(x,y)$ for a trial $s \le d_i$ at index $i$. Insert $(x,y+s)$ if $s < H_i$, then $(x+s,y)$ if $s < W_i$. Equality joins the corresponding edge to the staircase. This preserves the lower set. Surviving starts keep their positions and their pinned tiles or absences in the completion being followed. New starts have minimum 1. Select a pair afresh after each placement that leaves the staircase open.

At $m = 2$ the occupied region is a rectangle. Once at least two tiles have been placed, record such a closure and stop. Any further extension would be compound. Induction now gives a path to closure for every simple completion in the unpruned tree. Each size tried is bounded by a finite facing distance, and the order ceiling bounds the depth. This proves finiteness with both dimensions free. We justify each deletion below along a path in this unpruned tree.

\subsection{Partitions and the order budget}

\textbf{Lemma 3.2.} At every junction of an open staircase $(m \ge 3)$, at least one facing leg is exactly a concatenation of full sides of future tiles.

\textbf{Proof.} On a horizontal leg away from an outer wall, the first tile begins at the start, and tiles against the leg meet end to end. Only the last can project past the tip. The vertical leg has the analogous description from its lower start. If both last tiles projected past the tip their interiors would overlap. If one leg is on the outer wall, the other ends exactly at that wall. Endpoints coinciding at a four-way meeting are allowed.\hfill\(\square\)

Let $N$ be the order ceiling, $n$ the number placed and $m$ the number of starts. Define the insertion budget

\[
r=N-n-(m-2).
\]

The number of starts decreases by at most one per step, so at least $m-2$ more placements are needed. Replacing a start by $j$ starts reduces $r$ by precisely $j$. Thus $r$ bounds the total number of future insertions. Inserting $(x+s,y)$ introduces the abscissa $x+s$, and inserting $(x,y+s)$ introduces the ordinate $y+s$. Count the axes separately. The right edge of each new tile either has the next active abscissa or introduces a new one. The top edge has the analogous property. Every needed right or top coordinate absent from the current lists must therefore be paid for at least once, even if it occurred earlier and was forgotten.

\section{Reduction to a 24-tile patch}

Take the squares in the order-44 certificate satisfying $x+s \le 150$ and $y+s \le 113$. Equivalently, take Table A rows \textbf{1--22, 24 and 25}. Row 23 extends above the window. The first 20 tiles fill Anderson’s reflected $101 \times 59$ region with a $47 \times 10$ northeast notch. The remaining four are

{\small
\begin{verbatim}
(0,59,54)   (54,49,64)   (101,0,49)   (118,49,32)
\end{verbatim}
}

The 64 in row 22 covers the old notch. All 24 squares have disjoint interiors and avoid the interior of $[118,150] \times [81,113]$. Their total area is $15926 = 150 \cdot 113 - 32^2$. They therefore fill the lower set in the $150 \times 113$ box with that $32 \times 32$ northeast notch. The starts, each with minimum 1, are $(0,113)$, $(118,81)$ and $(150,0)$.

\textbf{Finite implication.} Through order 44, every simple completion from the normalized 9 either equals Moroń’s or contains the 24-tile patch. Set $N = 44$. To check the implication, transpose both the orientation of \S~3.1 and the target patch. For each $c$ from 1 to 8 place $(0,0,9)$ and $(9,0,c)$. The starts are $(0,9)$, $(9,c)$ and $(9+c,0)$. The tile at $(0,9)$ must exceed $c$. Retain that strict bound until the start is occupied. The count of target triples already present is 1, plus one exactly when $c = 8$.

Count a visit on entry. First stop if all 24 exact targets have appeared. Next stop at a rectangular closure. At an open node write $a < b$ for the two least unused positive lengths. Reject if, at some junction, both facing lengths are already used and both are less than $a+b$. Neither leg could then be a singleton or a longer exact partition, contrary to Lemma 3.2.

Choose the \textbf{first} eligible pair minimizing the sum of the facing lengths. Here either fitting start may be taken, left first and then right as separate children, with unused sizes in increasing order. Impose no new deferred minimum. When both fit, both alternatives are allowed and the next pair is recomputed in each child. Before entering a child, skip the trial if it would insert more than $r$ starts. Thus no negative-budget call contributes. Increment the target count only for a match in both coordinates and side.

Counting each initial pair and omitting the lone 9 gives \textbf{77,443,210 visits} over the eight values of $c$. The computation stops at the target 597 times, at orders 24 through 37. These are path counts with possible repetitions. Just one other path closes, and transposing back gives exactly the nine triples of \S~2. The supplement gives the histogram and code.

\textbf{Restart.} Follow the tiles of any nonexceptional simple completion of order at most 44. The lemmas preserve a path to closure or to a target stop. Since the only off-target closure is the exception, this completion contains the patch. Restore the original orientation and remove all other tiles, even those placed before the last target. What remains is the lower set verified above. Its three starts, the 24 used sizes and no deferred restrictions suffice for a restart. Forgetting restrictions can only enlarge the continuation set. The patch need not be the first 24 placements on a path. This implication is limited to the stated ceiling.

\section{Exclusion and the equality case}

\subsection{Necessary conditions for a completion}

For a facing leg of length $w$ let $f$ be its first-piece minimum. A one-piece partition requires $w \ge f$ and an unused $w$. A partition with at least two pieces requires

\[
w\ \ge\ a+\max(b,f).
\]

Indeed, any two distinct available lengths sum to at least $a+b$, and the first plus any other sum to at least $f+a$. We may replace $f$ by the effective minimum $\max(a,f)$ even when this minimum is itself spent. If both effective minima exceed their respective facing lengths, the junction is impossible by Lemma 3.2.

If either leg permits a singleton, charge nothing. If neither does, reject when both legs fall short of their respective two-piece bounds. In the remaining case charge one insertion at the junction. An internal cut in the exact partition has a right or top coordinate strictly inside an open gap of active abscissae or ordinates. Different junctions have disjoint gaps on each axis. Since the axes are paid for separately, the charges add. Reject when their sum exceeds $r$.

Consider a trial $s$ at a start with $d = \min(W,H)$. Subtract from $r$ the charges at all junctions \textbf{except} the at most two incident to that start. Call the remainder $t$. A trial $s = d$ needs one insertion if $W \ne H$ and none if $W = H$. Any such insertion lies in an incident gap or beyond an extreme, so it cannot pay a subtracted charge.

\textbf{Lemma 5.1.} For $s < d$ one needs $t \ge 3$ and $s \ge a+b$. If $t = 3$ then $3s > 2d$. If $t = 4$ then $2s \ge d+a$.

\textbf{Proof.} Two new starts cost two insertions. At their junction Lemma 3.2 gives an exact partition of at least one exposed side of length $s$. Since $s$ is spent, it must split into $h \ge 2$ distinct pieces. Even before the trial the two least available lengths sum to $a+b$.

Suppose the top side partitions. Measure offsets from the trial’s lower-left corner. In addition to $x = s$ and $y = s$, count $h-1$ interior $x$ cuts and a height $y = s+p$ for each piece $p$ with $s+p < d$. These heights are distinct. All counted coordinates are inside incident gaps or beyond the current extreme on their axis, so none pays a subtracted charge. Interchange axes for the right side. Hence

\[
t\ \ge\ 2+(h-1)+\#\{p:s+p<d\}.
\]

At $t = 3$ there are two pieces, both at least $d-s$, and distinctness gives $s > 2(d-s)$. At $t = 4$, if all $h$ pieces had $s+p < d$, the right side would be $2h+1 \ge 5$. Thus one piece is at least $d-s$ and a different one is at least $a$. Hence $s \ge (d-s)+a$, or $2s \ge d+a$, with equality allowed.\hfill\(\square\)

\textbf{Why the wall matters.} In a reorientation of Moroń’s dissection the four tiles $(0,0,14)$, $(0,14,10)$, $(10,14,4)$ and $(14,0,18)$ give starts $(0,24)$, $(10,18)$ and $(32,0)$. With $N = 9$ the budget is $r = 4$. The strict trial $(0,24,9)$ is valid. It meets the left wall and reaches the top wall at height 33. There is no tile above it. The tiles $(9,24,1)$, $(9,25,8)$, $(10,18,7)$ and $(17,18,15)$ complete the rectangle. Requiring neighbours across both new sides would lose this completion.

\subsection{Exact computation}

For each eligible pair sum $\max(0,w-f+1)$ over its two facing legs, using the respective lengths $w$ and effective minima $f$. Choose the \textbf{last} pair attaining the least score. Use the disjoint rule of \S~3.2. Visit the right branch first and try sizes downwards on each branch. Each lower threshold for strict trials remains violated as the size decreases, so a failed threshold ends that loop.

Both runs use the junction tests, charges and insertion costs. \textbf{Level 2} at $N = 43$ uses the first sentence of Lemma 5.1. \textbf{Level 3} at $N = 44$ adds its two conditional inequalities. Only the two least unused lengths are needed for these bounds. If $s = a$, promote $b$ to $a$. Starting from the old $b$, advance to an unused value strictly larger than the current $a$. This gives the new $b$, which is at most $n+2$ with $n$ lengths used.

\textbf{Partition of the traversal.} Number split roots from zero in depth-first order. A path receives an index at its first node with $r \le 9$ or with both $r \le 11$ and $m \ge 5$. The whole subtree keeps that index. A job accepts indices of one residue modulo 12 at 43 or modulo 20 at 44. Skipping other indexed subtrees leaves subsequent indices unchanged.

Count a visit after the residue check and before testing for closure or pruning. Include the initial patch. A separate traversal skipping every indexed subtree gives 16,409 and 73,381 common visits respectively, with no closure. Count these common visits just once in the merged totals. No final simplicity or gcd test suppresses a rectangular leaf.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
\textbf{Ceiling N} & \textbf{Roots} & \textbf{Visits} & \textbf{Closures} \\
\midrule
43 & 236,720 & 948,887,220 & 0 \\
44 & 693,073 & 1,997,153,597 & 1 \\
\bottomrule
\end{tabular}
\end{center}

\textbf{Arithmetic.} The transposed reduction starts with coordinates at most 17. Each new side is bounded by an old finite gap, so 42 more placements give at most $17 \cdot 2^{42}$, with even twice this below $2^{53}$. The observed maximum is 580. In the extension a coordinate over 200,000 aborts the run before expansion. A newly stored coordinate is therefore at most 400,000, well inside signed 32-bit range. The side bitmap has 262,144 entries. A trial side is bounded by the parent maximum, and $b \le 46$.

With one tile there are two starts. Each placement adds at most one net start, giving $m \le n+1$. A stride of 64 with 64 rows suffices for the lists and sentinels. The two extension peaks are 2,233 and 2,495. A missing clearance is treated as infinity and is never used as a finite loop limit. All visit counts and finite integer comparisons fit exactly below $2^{53}$.

\textbf{Exclusion.} By \S~4 a nonexceptional simple tiling of order at most 43 would give a closure in the first row. There is none. Section 2 now proves that the minimum beyond Moroń is 44.

\textbf{Uniqueness.} The second row includes order 44. The sole closure has 44 tiles and agrees triple for triple with \S~2 after sorting by side. Each isometry class has the unique orientation of \S~3.1. Thus no second class attains the minimum. This completes the computer-assisted proof of Theorem 1.\hfill\(\square\)

\section{Keeping the corner while changing the order}

Take Anderson’s 20-tile corner as a seed. Following the idea of Trial’s Ell-grow, we retain an unfinished region. The fixed beginning has 62 squares. Each regular step adds 14, and at selected indices a separate group of 15 closes the rectangle. The single-notch condition is needed only at the ends of blocks.

For $Z(i) = (a,v,u,b)$ define

\[
L(i)=([0,a]\times[0,b+v])\ \cup\ ([a,a+u]\times[0,b]).
\]

The northeast notch has width $u$ and height $v$. Let $P$ be the 62 triples of Table A, read down the left column of triples and then down the right. Table B gives the 14 squares of $T(1)$ and $T(2)$. Pair the two triples on each row exactly as printed, without sorting, translation or rescaling. Use

\[
\begin{aligned}
Z(1)&=(4016,3145,2930,6177),\\
Z(2)&=(23316,18327,17026,36111),\\
X(i+2)&=6X(i+1)-X(i)\qquad(i\ge1)
\end{aligned}
\]

for each component of $Z$ and for each entry of the aligned triples in $T$. Thus $T(i)$ is a list of 14 squares in absolute coordinates. Write $Q(n)$ for $P$ followed by $T(1),\ldots,T(n-1)$. We will prove that $Q(n)$ fills $L(n)$.

For $k \ge 0$ set $n = 2+5k$. Append the 15 squares $C(k)$ to $Q(n)$. Table C pairs the triples of $C(0)$ and $C(1)$ by row in the same way. For their entries and the exterior dimensions $D(k) = (W(k),H(k))$ use

\[
\begin{aligned}
D(0)&=(84100,78622),\\
D(1)&=(565637692,528820855),\\
Y(k+2)&=6726Y(k+1)-Y(k)\qquad(k\ge0).
\end{aligned}
\]

These definitions give integers and $62 + 14(n-1) + 15 = 91 + 70k$ tiles. Rows 19 and 20 of $P$ are $(8,9,1)$ and $(0,0,9)$, so coverage will give primitivity and the prescribed corner. The first three exteriors are as follows.

\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
\textbf{Order} & \textbf{Width} & \textbf{Height} \\
\midrule
91 & 84,100 & 78,622 \\
161 & 565,637,692 & 528,820,855 \\
231 & 3,804,479,032,292 & 3,556,848,992,108 \\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{233pt}
\centering\sffamily\footnotesize A. Order 91 \quad $84{,}100 \times 78{,}622$\par\smallskip
\begin{tikzpicture}[line width=.22pt,line join=round]
  \TileUnit=179sp\relax
  \Tile{24}{29}{30}{fixed}{0}
  \Tile{0}{35}{24}{fixed}{0}
  \Tile{74}{22}{27}{fixed}{0}
  \Tile{54}{29}{20}{fixed}{0}
  \Tile{18}{29}{6}{fixed}{0}
  \Tile{0}{17}{18}{fixed}{0}
  \Tile{62}{17}{12}{fixed}{0}
  \Tile{33}{0}{29}{fixed}{0}
  \Tile{18}{14}{15}{fixed}{0}
  \Tile{79}{0}{22}{fixed}{0}
  \Tile{74}{17}{5}{fixed}{0}
  \Tile{62}{0}{17}{fixed}{0}
  \Tile{15}{14}{3}{fixed}{0}
  \Tile{8}{10}{7}{fixed}{0}
  \Tile{0}{9}{8}{fixed}{0}
  \Tile{19}{0}{14}{fixed}{0}
  \Tile{15}{10}{4}{fixed}{0}
  \Tile{9}{0}{10}{fixed}{0}
  \Tile{8}{9}{1}{fixed}{0}
  \Tile{0}{0}{9}{fixed}{0}
  \Tile{0}{59}{54}{fixed}{0}
  \Tile{54}{49}{64}{fixed}{0}
  \Tile{0}{113}{118}{fixed}{0}
  \Tile{101}{0}{49}{fixed}{0}
  \Tile{118}{49}{32}{fixed}{0}
  \Tile{150}{0}{81}{fixed}{0}
  \Tile{118}{81}{113}{fixed}{0}
  \Tile{118}{194}{37}{fixed}{0}
  \Tile{0}{231}{155}{fixed}{0}
  \Tile{155}{194}{192}{fixed}{0}
  \Tile{0}{386}{328}{fixed}{0}
  \Tile{231}{0}{194}{fixed}{0}
  \Tile{347}{194}{78}{fixed}{0}
  \Tile{347}{272}{114}{fixed}{0}
  \Tile{328}{386}{133}{fixed}{0}
  \Tile{328}{519}{195}{fixed}{0}
  \Tile{461}{457}{62}{fixed}{0}
  \Tile{523}{457}{257}{fixed}{0}
  \Tile{0}{714}{780}{fixed}{0}
  \Tile{461}{272}{185}{fixed}{0}
  \Tile{646}{323}{134}{fixed}{0}
  \Tile{646}{272}{51}{fixed}{0}
  \Tile{697}{240}{83}{fixed}{0}
  \Tile{425}{0}{272}{fixed}{0}
  \Tile{697}{0}{240}{fixed}{0}
  \Tile{780}{240}{157}{fixed}{0}
  \Tile{937}{0}{397}{fixed}{0}
  \Tile{780}{397}{554}{fixed}{0}
  \Tile{1334}{0}{962}{fixed}{0}
  \Tile{1323}{951}{11}{fixed}{0}
  \Tile{780}{951}{543}{fixed}{0}
  \Tile{1323}{962}{532}{fixed}{0}
  \Tile{1855}{962}{441}{fixed}{0}
  \Tile{2296}{0}{1403}{fixed}{0}
  \Tile{1855}{1403}{1844}{fixed}{0}
  \Tile{3699}{0}{3247}{fixed}{0}
  \Tile{0}{1494}{1855}{fixed}{0}
  \Tile{1855}{3247}{102}{fixed}{0}
  \Tile{0}{3349}{1957}{fixed}{0}
  \Tile{1957}{3247}{2059}{fixed}{0}
  \Tile{4016}{3247}{2930}{fixed}{0}
  \Tile{0}{5306}{4016}{fixed}{0}
  \Tile{6946}{0}{5962}{regular}{0}
  \Tile{6946}{5962}{215}{regular}{0}
  \Tile{4016}{6177}{3145}{regular}{0}
  \Tile{7161}{5962}{3360}{regular}{0}
  \Tile{10521}{5962}{2387}{regular}{0}
  \Tile{12908}{0}{8349}{regular}{0}
  \Tile{10521}{8349}{10736}{regular}{0}
  \Tile{21257}{0}{19085}{regular}{1}
  \Tile{0}{9322}{10521}{regular}{0}
  \Tile{10521}{19085}{758}{regular}{0}
  \Tile{0}{19843}{11279}{regular}{1}
  \Tile{11279}{19085}{12037}{regular}{1}
  \Tile{23316}{19085}{17026}{regular}{1}
  \Tile{0}{31122}{23316}{regular}{1}
  \Tile{40342}{0}{43758}{closing}{1}
  \Tile{49236}{43758}{34864}{closing}{1}
  \Tile{33613}{36111}{6729}{closing}{0}
  \Tile{39424}{42840}{918}{closing}{0}
  \Tile{39424}{43758}{9812}{closing}{1}
  \Tile{24184}{53570}{25052}{closing}{1}
  \Tile{33613}{42840}{5811}{closing}{0}
  \Tile{34505}{48651}{4919}{closing}{0}
  \Tile{33613}{48651}{892}{closing}{0}
  \Tile{30478}{49543}{4027}{closing}{0}
  \Tile{23316}{36111}{10297}{closing}{0}
  \Tile{30478}{46408}{3135}{closing}{0}
  \Tile{23316}{46408}{7162}{closing}{0}
  \Tile{23316}{53570}{868}{closing}{0}
  \Tile{0}{54438}{24184}{closing}{1}
\end{tikzpicture}
\end{minipage}\hspace{12pt}%
\begin{minipage}[t]{165pt}
\centering\sffamily\footnotesize B. Fixed region \quad $6{,}946 \times 9{,}322$\par\smallskip
\begin{tikzpicture}[line width=.22pt,line join=round]
  \TileUnit=1528sp\relax
  \Tile{24}{29}{30}{fixed}{0}
  \Tile{0}{35}{24}{fixed}{0}
  \Tile{74}{22}{27}{fixed}{0}
  \Tile{54}{29}{20}{fixed}{0}
  \Tile{18}{29}{6}{fixed}{0}
  \Tile{0}{17}{18}{fixed}{0}
  \Tile{62}{17}{12}{fixed}{0}
  \Tile{33}{0}{29}{fixed}{0}
  \Tile{18}{14}{15}{fixed}{0}
  \Tile{79}{0}{22}{fixed}{0}
  \Tile{74}{17}{5}{fixed}{0}
  \Tile{62}{0}{17}{fixed}{0}
  \Tile{15}{14}{3}{fixed}{0}
  \Tile{8}{10}{7}{fixed}{0}
  \Tile{0}{9}{8}{fixed}{0}
  \Tile{19}{0}{14}{fixed}{0}
  \Tile{15}{10}{4}{fixed}{0}
  \Tile{9}{0}{10}{fixed}{0}
  \Tile{8}{9}{1}{fixed}{0}
  \Tile{0}{0}{9}{fixed}{0}
  \Tile{0}{59}{54}{fixed}{0}
  \Tile{54}{49}{64}{fixed}{0}
  \Tile{0}{113}{118}{fixed}{0}
  \Tile{101}{0}{49}{fixed}{0}
  \Tile{118}{49}{32}{fixed}{0}
  \Tile{150}{0}{81}{fixed}{0}
  \Tile{118}{81}{113}{fixed}{0}
  \Tile{118}{194}{37}{fixed}{0}
  \Tile{0}{231}{155}{fixed}{0}
  \Tile{155}{194}{192}{fixed}{0}
  \Tile{0}{386}{328}{fixed}{0}
  \Tile{231}{0}{194}{fixed}{0}
  \Tile{347}{194}{78}{fixed}{0}
  \Tile{347}{272}{114}{fixed}{0}
  \Tile{328}{386}{133}{fixed}{0}
  \Tile{328}{519}{195}{fixed}{0}
  \Tile{461}{457}{62}{fixed}{0}
  \Tile{523}{457}{257}{fixed}{0}
  \Tile{0}{714}{780}{fixed}{0}
  \Tile{461}{272}{185}{fixed}{0}
  \Tile{646}{323}{134}{fixed}{0}
  \Tile{646}{272}{51}{fixed}{0}
  \Tile{697}{240}{83}{fixed}{0}
  \Tile{425}{0}{272}{fixed}{0}
  \Tile{697}{0}{240}{fixed}{0}
  \Tile{780}{240}{157}{fixed}{0}
  \Tile{937}{0}{397}{fixed}{0}
  \Tile{780}{397}{554}{fixed}{0}
  \Tile{1334}{0}{962}{fixed}{1}
  \Tile{1323}{951}{11}{fixed}{0}
  \Tile{780}{951}{543}{fixed}{0}
  \Tile{1323}{962}{532}{fixed}{0}
  \Tile{1855}{962}{441}{fixed}{0}
  \Tile{2296}{0}{1403}{fixed}{1}
  \Tile{1855}{1403}{1844}{fixed}{1}
  \Tile{3699}{0}{3247}{fixed}{1}
  \Tile{0}{1494}{1855}{fixed}{1}
  \Tile{1855}{3247}{102}{fixed}{0}
  \Tile{0}{3349}{1957}{fixed}{1}
  \Tile{1957}{3247}{2059}{fixed}{1}
  \Tile{4016}{3247}{2930}{fixed}{1}
  \Tile{0}{5306}{4016}{fixed}{1}
\end{tikzpicture}
\end{minipage}
\par\smallskip
{\footnotesize\sffamily \textcolor{fixed}{\rule{8pt}{8pt}}~Fixed region $P$ \quad \textcolor{regular}{\rule{8pt}{8pt}}~Regular layer $T(1)$ \quad \textcolor{closing}{\rule{8pt}{8pt}}~Closing group $C(0)$\par}
\caption{The order-91 rectangle and the fixed 62-tile region $P$ at separate scales. In the complete rectangle the fixed region lies at the southwest. The 14 squares of $T(1)$ extend it to $L(2)$, and the 15 squares of $C(0)$ complete the exterior. The unfilled northeast notch of $P$ measures $2930 \times 3145$. Selected labels are side lengths.}
\end{figure}

\section{Transporting the finite checks}

Let $M$ have rows $(6,-1)$ and $(1,0)$. It advances the column with entries $X(i+1),X(i)$. Its determinant is 1. The traces of its powers from 0 to 5 are 2, 6, 34, 198, 1154 and 6726. By Cayley--Hamilton for $M^5$, any fixed shift of an open sequence sampled every fifth index satisfies the closing recurrence. Within each comparison below, the entries thus follow the same recurrence, including sums of coordinates and side lengths.

\textbf{Comparison lemma.} Track a fixed list of labels at two successive indices. Suppose tied labels stay tied and each initially positive difference $d$ has gap $e \ge d$ at the second index between the same labels. For recurrence coefficient $c \ge 2$, their next gap is $ce-d \ge (c-1)e \ge e$. Two zero gaps stay zero. Induction preserves the weak order. One may check just adjacent entries after sorting by first value and carrying the same labels to the second index.

For geometry use both endpoints on each axis separately, retaining repetitions and representing each L by its two boxes. For side-length lists include zero once. Use the following four lists.

\textbf{O(i)} takes the endpoints of $L(i),L(i+1),L(i+2),T(i),T(i+1)$. Start at $i = 1$.

\textbf{F(k)} takes the endpoints of $L(n-1),L(n),T(n-1),C(k)$ and the exterior, with $n = 2+5k$. Start at $k = 0$.

\textbf{S(i)} takes the sides of $T(i)$ through $T(i+3)$. Start at $i = 1$.

\textbf{G(k)} takes the sides of $T(n-3),T(n-2),T(n-1),C(k)$. Start at \textbf{$k = 1$}. At $k = 0$ there is just one regular layer, so compare all 91 sides directly.

We obtain the following values from Tables B--C and the recurrences. Each geometry row holds separately on both axes. The minimum gain is the least $e-d$ over positive initial gaps. The checker compares all ordered pairs. The same minima follow from adjacent comparisons because each longer gap is a sum of consecutive gaps and the gains are nonnegative.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\textbf{List} & \textbf{Labels} & \textbf{Levels} & \textbf{Min gap} & \textbf{Min gain} \\
\midrule
O & 68 & 17 & 215 & 1,086 \\
F & 68 & 17 & 215 & 1,502,814 \\
S & 57 & 57 & 215 & 1,086 \\
G & 58 & 58 & 44,245 & 297,547,906 \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Coverage}

For each identity, subdivide at every endpoint on each axis from either side. Count the boxes on each side covering each open cell. The two counts agree and are 0 or 1. All boxes have positive extents and nonnegative lower coordinates. Taking closures accounts for edges and vertices.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
\textbf{Input and target} & \textbf{x levels} & \textbf{y levels} & \textbf{Cells filled} \\
\midrule
P fills L(1) & 34 & 31 & 989 \\
L(1) with T(1) fills L(2) & 10 & 10 & 80 \\
L(2) with C(0) fills D(0) & 10 & 10 & 81 \\
\bottomrule
\end{tabular}
\end{center}

An open cell lies in a box exactly when both coordinate intervals lie between the corresponding endpoints. These comparisons, including those against zero, persist by O for the open step and F for the closing step. Thus $Q(n)$ fills $L(n)$ by induction, and each closing group completes the exterior. Every square uses the same side variable on both axes.

\subsection{No repeated sides}

Direct comparison gives 90 distinct sizes in $Q(3)$. In every row of $T$ the second side exceeds the first, and the recurrence preserves strict growth. The largest fixed side is 4016, below the least side 7591 of $T(3)$. List S separates each regular layer internally and any two at distance at most three. It also preserves $\max T(i) < \min T(i+3)$, initially $23316 < 44245$, where extrema refer to sides. Rowwise growth separates all more distant layers.

At $k = 0$ the 91 sides are distinct. For $k \ge 1$, G separates $C(k)$ internally and from the last three regular layers. It preserves $\max T(n-3) < \min C(k)$, initially $4615904 < 5844517$. All earlier regular layers have smaller maxima, as does the fixed part. This excludes collisions at every distance.

\section{Simplicity from a local box test}

A proposed rectangle might pass through arbitrarily many old layers. It suffices to test a larger set of boxes determined by two adjacent groups.

\textbf{Localization lemma.} Suppose an old tiled lower set contains no rectangle made of two or more tiles. Write the tiling as a core and a last layer $R$, and append a group $N$ without interior overlap. Suppose each tile of $N$ has its right edge strictly beyond the core width and its top strictly above the core height. In a rectangular union using any new tile, the northeast tile belongs to $N$. Its northwest and southeast tiles belong to $R \cup N$.

\textbf{Proof.} Each corner has a tile covering a small inner quadrant, by finiteness. If the northeast tile were old, the old lower set would contain the entire box below and to the left of its northeast point, leaving no area for a new tile. The top and right sides of the union therefore exceed the corresponding core extents. The northwest tile reaches that top and the southeast tile reaches that right side. Neither can lie in the core.\hfill\(\square\)

For growth use core $L(i)$, $R = T(i)$ and $N = T(i+1)$. For closure use core $L(n-1)$, $R = T(n-1)$ and $N = C(k)$. In both initial tests the core has width 6946 and height 9322. The minimum right and minimum top of new tiles are $(41643,34810)$ for growth and $(24184,42840)$ for closure. The strict comparisons persist by O and F.

In a genuine union the northwest tile supplies the left coordinate and the southeast tile the bottom coordinate. Both are wholly contained in the box and belong to $R \cup N$. Neither need be distinct from the northeast tile. We make no assumption about the southwest tile.

\textbf{Finite test.} Set $A = R \cup N$. For each northeast candidate $(x,y,s)$ in $N$, independently take every distinct left coordinate $l \le x$ and every distinct bottom coordinate $b \le y$ occurring in $A$. Form

\[
B=[l,x+s]\times[b,y+s].
\]

Discard $B$ if a tile of $A$ overlaps it in positive area without being wholly contained. Equivalently, there is strict overlap on both axes and at least one tile edge extends outside the box. The tile could neither be included nor omitted in a union equal to $B$. Every genuine new union is tested. Independent choices of left and bottom coordinates may introduce extra candidates, and ignoring core tiles can only increase the survivor set.

For the base take $N = Q(2)$ and $R$ empty. All tiles are tested and localization is unnecessary. The finite checks give the following complete sets.

\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
\textbf{Test} & \textbf{Boxes tried} & \textbf{Uncut} & \textbf{Entire uncut set} \\
\midrule
Q(2) & 21,096 & 76 & Its individual tiles \\
T(1), T(2) & 1,132 & 14 & T(2) tiles \\
T(1), C(0) & 1,814 & 16 & C(0) tiles and exterior \\
\bottomrule
\end{tabular}
\end{center}

The test compares all four coordinates of each surviving box with the allowed set. Candidate generation, positive overlap, containment and equality with the exterior use only endpoint order and ties. Lists O and F therefore transport the last two rows to every required index. No omitted core tile can undo a witnessed cut.

It follows that $Q(2)$ and hence its subset $P$ have no multi-tile rectangular union. If the old open tiling has none, any such union after growth would use a new tile, contradicting the second row. At closure the third row permits only the entire exterior as a multi-tile rectangle. This proves simplicity.

Finally, $W-H$ starts at 5478 and 36816837 and stays positive by the closing recurrence. Substitution at $k+2$ shows that the following determinant is constant.

\[
W(k)H(k+1)-W(k+1)H(k)=2267285076.
\]

Divide by $H(k)H(k+1)>0$ to obtain strict decrease of the aspect ratio. Distinct orders already give infinitude, and the exteriors are even pairwise nonsimilar. This proves Theorem 2.\hfill\(\square\)

\section{The signed update and the five-step sampling}

Theorem 2 follows from the positive tables. The calculations here explain their indexing and the chosen stride. They impose no necessity on other constructions.

\subsection{The sign change}

The first 48 fixed tiles fill $L(0)$ for $Z(0) = (780,543,554,951)$. Write $z = (a,v,-u,-b)$ as a column and let

\[
A=\begin{pmatrix}
5&60&38&12\\
12&179&118&40\\
4&80&55&20\\
4&94&66&25
\end{pmatrix}.
\]

For the signed states $z(i)$ corresponding to $Z(i)$ consider the rational plane given by

\[
5z_1+2z_2+9z_3=0,\qquad -4z_1+11z_2+3z_4=0.
\]

The two forms are independent. Twice the first plus the second, divided by three, is $2z_1+5z_2+6z_3+z_4$, the redundant third check in the supplement. Both $z(0)$ and $z(1)$ lie on the plane. Their first two components have determinant 272412, so the two states form a rational basis. Direct multiplication gives

\[
Az(0)=z(1),\qquad Az(1)=6z(1)-z(0)=z(2).
\]

Thus the plane is invariant. The polynomial $A^2-6A+I$ kills $z(0)$ and hence also $z(1)=Az(0)$, so it vanishes on the plane. This proves the update along the sequence.

In row 2 of Table B the aligned side is \textbf{$v-u$}. The opposite convention $u-v$ gives $11,-215,-1301$ at indices 0, 1 and 2. The aligned row is $(a+u,b+u-v,v-u)$, as one checks at indices 1 and 2 and then by linearity. Extrapolating $6T(1)-T(2)$ gives $(1334,962,-11)$ in this row. Reversing both directions gives the physical square $(1323,951,11)$, exactly row 50 of $P$. The other 13 extrapolated triples already agree with their rows in 49--62.

Using the positive row 50 directly as the earlier term in the forward recurrence would give $(40353,34821,1279)$ in place of $(40342,34810,1301)$. Thus the regular recurrence begins at $T(1)$.

\subsection{Which update is periodic modulo 41}

\[
M^5=\begin{pmatrix}6930&-1189\\1189&-204\end{pmatrix}\equiv I_2\pmod {41}.
\]

On the invariant plane, reducing powers by $A^2=6A-I$ gives $A^5 = 1189A-204I$. Since $1189 = 29 \cdot 41$ and $-204 \equiv 1$ modulo 41, the five-step map fixes every integral state on that plane modulo 41. The exact identity needs no assumption that the two states form a lattice basis. In the ambient four-dimensional space the first row of $A^5$ modulo 41 is $(30,10,22,25)$, so the unrestricted identity is false.

Concatenate the 45 entries of $C(k)$ in row order followed by the two dimensions of $D(k)$. Write $J$ and $K$ for the vectors at $k = 0$ and $k = 1$. Define a scaled interpolation at consecutive open indices by

\[
\begin{aligned}
U_2&=41J,\qquad U_3=(K+204J)/29,\\
U_{i+2}&=6U_{i+1}-U_i\qquad(i\ge2).
\end{aligned}
\]

All 47 divisions are exact. The second row of $M^5$ acting on the column with entries $U_3,U_2$ gives

\[
U_7=1189U_3-204U_2=41K.
\]

Both sampled sequences satisfy the closing recurrence. In the same flattened order,

\[
U_{2+5k}=41\bigl(C(k),D(k)\bigr)\qquad(k\ge0).
\]

For geometric consistency between samples, take the endpoints of $41L(i)$, the 15 scaled squares and the scaled exterior from $U_i$ at $i = 2,3$. On each axis there are 36 labels, 10 levels, minimum gap 35588 and minimum gain 172053. The comparison lemma transports the initial scaled coverage identity to every subsequent index.

Starting at $i = 2$, the last two components of $U_i$ modulo 41 have successive residues

\[
(0,0),\quad (34,17),\quad (40,20),\quad (1,21),\quad (7,24).
\]

They repeat by the companion identity. The width alone rules out every unsampled class after division by 41. At the sampled indices all entries divide exactly. This integrality criterion applies only to this interpolation at this scale. It places no restriction on orders outside the progression.

\clearpage
\pdfbookmark[1]{Tables A--C. Complete integer data}{tables}
\section*{Tables A--C. Complete integer data}

All triples are $(x,y,s)$ in the lower-left frame. Read Table A down rows 1--31 on the left, then 32--62 on the right. In Tables B and C the two triples on one row give consecutive initial values for that row. Do not sort, translate or rescale either list.

\pdfbookmark[2]{A. Fixed tiles P}{fixedtiles}
\subsection*{A. Fixed tiles P}

{\small
\begin{verbatim}
 #    x    y    s        #    x    y    s
 1   24   29   30       32  231    0  194
 2    0   35   24       33  347  194   78
 3   74   22   27       34  347  272  114
 4   54   29   20       35  328  386  133
 5   18   29    6       36  328  519  195
 6    0   17   18       37  461  457   62
 7   62   17   12       38  523  457  257
 8   33    0   29       39    0  714  780
 9   18   14   15       40  461  272  185
10   79    0   22       41  646  323  134
11   74   17    5       42  646  272   51
12   62    0   17       43  697  240   83
13   15   14    3       44  425    0  272
14    8   10    7       45  697    0  240
15    0    9    8       46  780  240  157
16   19    0   14       47  937    0  397
17   15   10    4       48  780  397  554
18    9    0   10       49 1334    0  962
19    8    9    1       50 1323  951   11
20    0    0    9       51  780  951  543
21    0   59   54       52 1323  962  532
22   54   49   64       53 1855  962  441
23    0  113  118       54 2296    0 1403
24  101    0   49       55 1855 1403 1844
25  118   49   32       56 3699    0 3247
26  150    0   81       57    0 1494 1855
27  118   81  113       58 1855 3247  102
28  118  194   37       59    0 3349 1957
29    0  231  155       60 1957 3247 2059
30  155  194  192       61 4016 3247 2930
31    0  386  328       62    0 5306 4016
\end{verbatim}
}

\clearpage
\pdfbookmark[2]{B. Regular layers}{regularlayers}
\subsection*{B. Regular layers}

{\small
\begin{verbatim}
        T(1)                   T(2)
 #     x     y     s        x      y      s
 1  6946     0  5962    40342      0  34810
 2  6946  5962   215    40342  34810   1301
 3  4016  6177  3145    23316  36111  18327
 4  7161  5962  3360    41643  34810  19628
 5 10521  5962  2387    61271  34810  13881
 6 12908     0  8349    75152      0  48691
 7 10521  8349 10736    61271  48691  62572
 8 21257     0 19085   123843      0 111263
 9     0  9322 10521        0  54438  61271
10 10521 19085   758    61271 111263   4446
11     0 19843 11279        0 115709  65717
12 11279 19085 12037    65717 111263  70163
13 23316 19085 17026   135880 111263  99226
14     0 31122 23316        0 181426 135880
\end{verbatim}
}

\pdfbookmark[2]{C. Closing groups}{closinggroups}
\subsection*{C. Closing groups}

{\small
\begin{verbatim}
        C(0)                         C(1)
 #     x     y     s           x         y         s
 1 40342     0 43758   271311266         0 294326426
 2 49236 43758 34864   331143263 294326426 234494429
 3 33613 36111  6729   226058159 242904777  45253107
 4 39424 42840   918   265142724 288157884   6168542
 5 39424 43758  9812   265142724 294326426  66000539
 6 24184 53570 25052   162649373 360326965 168493890
 7 33613 42840  5811   226058159 288157884  39084565
 8 34505 48651  4919   232058208 327242449  33084516
 9 33613 48651   892   226058159 327242449   6000049
10 30478 49543  4027   204973741 333242498  27084467
11 23316 36111 10297   156804856 242904777  69253303
12 30478 46408  3135   204973741 312158080  21084418
13 23316 46408  7162   156804856 312158080  48168885
14 23316 53570   868   156804856 360326965   5844517
15     0 54438 24184           0 366171482 162649373
\end{verbatim}
}

\clearpage
\pdfbookmark[1]{References and computation}{references}
\section*{References and computation}

\hangindent=1.6em\hangafter=1\noindent [1] Z. Moroń. \href{https://sbc.org.pl/Content/24643/PDF/24643.pdf\#page=48}{O rozkładach prostokątów na kwadraty}. \emph{Przegląd Matematyczno-Fizyczny} \textbf{3}, nos. 3--4 (1925), 152--153. See the nine-square example and the Fibonacci-ratio argument. See also the \href{https://squaring.net/history\_theory/z\_moron.html}{historical account of Moroń}.

\hangindent=1.6em\hangafter=1\noindent [2] I. Gambini. \emph{Quant aux carrés carrelés}. Doctoral thesis, Université de la Méditerranée, Aix-Marseille II, 1999. \href{https://prologyear.logicprogramming.org/docs/OpeningAddresses\_JeanRohmer\_GuyAlainNarboni.pdf\#page=21}{Reproduced title page}. The bounds and compound examples are cited through Anderson [4].

\hangindent=1.6em\hangafter=1\noindent [3] B. Trial and S. Anderson. Answers to \href{https://math.stackexchange.com/questions/4709043/do-perfect-squared-rectangles-with-corners-of-sizes-10-12-and-13-exist}{Do perfect squared rectangles with corners of sizes 10, 12 and 13 exist?} Mathematics Stack Exchange, question 4709043. Trial’s posts of 2 and 18 June 2024 and Anderson’s answer dated 15 December. See [4] for the dated account of the latter construction.

\hangindent=1.6em\hangafter=1\noindent [4] S. Anderson. \href{https://www.squaring.net/sq/ss/corner9\_order50\_notes.txt}{A New Simple Perfect Squared Rectangle with a Corner of Size 9}. December 2026. See the first two questions under “Some further mathematical questions”.

\hangindent=1.6em\hangafter=1\noindent [5] S. Anderson. \href{https://www.squaring.net/sq/sr/spsr/spsr\_boundary.html}{Simple Perfect Squared Rectangles by Boundary Conditions}. Squaring.net, corner and boundary sections.

\hangindent=1.6em\hangafter=1\noindent [6] Squaring.net. \href{https://www.squaring.net/sq/ss/s-pss.html}{‘Special’ Perfect Squared Squares}. Section on the minimum corner element in a simple perfect squared rectangle, including the order-50 example and subsequent questions. Status checked 26 December 2026.

\textbf{Data and computation.} The companion program \href{https://joshuawicoff.com/corner-nine/corner-nine-supplement.zip}{\texttt{corner9.cjs}} includes the complete certificate and family data. The geometric tests require no catalogue. For a separate check of the seed, decode [4] from the top down and send each triple of left position, depth and side $(x,d,s)$ to $(4270-x-s,3885-d-s,s)$. The triples wholly in $[0,101] \times [0,59]$ then give Table A rows 1--20 in order. Neither proof assumes completeness of a historical enumeration.

\textbf{Contributions.} Joshua Wicoff, Independent Researcher, selected the questions, directed the investigation and commissioned verification. OpenAI GPT models performed the searches, developed the constructions and proofs, wrote and tested the code, prepared the figures, checked the results and drafted and revised the text under his direction. The checks use shared data. The proofs have not been verified by a human mathematician. No priority claim is made.

\textbf{Licensing.} Original text and diagrams are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The original code is MIT-licensed. Third-party materials retain their own terms.

\end{document}